\documentclass[reqno]{amsart}
\usepackage[margin=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools,microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\setlist{topsep=2pt,itemsep=1.5pt,parsep=0pt}
\hypersetup{
  pdftitle={An Affirmative Answer to Question 7.1 of Choe and Jung on Higher Secant Complexes},
  pdfauthor={Linh V. H. Le}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\ol}[1]{\overline{#1}}

\title[Question 7.1 on Higher Secant Complexes]{An Affirmative Answer to Question 7.1 of Choe and Jung on Higher Secant Complexes}
\author{Linh V. H. Le}
\email{vhlinhle@gmail.com}
\date{December 2026}

\begin{document}

\begin{abstract}
In \emph{A Fr\"oberg type theorem for higher secant complexes} (\texttt{arXiv:2502.20987}), Choe and Jung asked whether every finite simple graph $G$ that is $\mathcal{F}_{q,1}$-, $\mathcal{F}_{q,2}$-, and $C_{2q+3}$-free for an integer $q \ge 3$ is necessarily $\mathcal{F}_{q+1,1}$-free (Question~7.1). We prove that this implication holds for every integer $q \ge 1$ (and in particular for all $q \ge 3$), removing the lower-secant hypothesis from Corollary~1.4 of Choe and Jung via an elementary argument on independent-set galleries and vertex-critical clique covers.
\end{abstract}

\maketitle

\section{Definitions and main result}

Throughout, a \emph{graph} $G = (V(G), E(G))$ means a finite simple (undirected, loopless) graph on a finite vertex set $V(G)$. For a subset $W \subseteq V(G)$, the \emph{induced subgraph} $G[W]$ has vertex set $W$ and edge set $\{\{u,v\} \in E(G) : u,v \in W\}$. The \emph{complement} $\ol{G}$ on $V(G)$ has $\{u,v\} \in E(\ol{G})$ if and only if $u \ne v$ and $\{u,v\} \notin E(G)$. For $s \ge 0$, $\ol{K_s}$ denotes the edgeless graph on $s$ vertices (with $\ol{K_0}$ the empty graph on $0$ vertices), and $H_1 \sqcup H_2$ denotes the disjoint union of graphs on disjoint vertex sets. For $m \ge 3$, $C_m$ denotes the cycle graph on $\{0,1,\dots,m-1\}$ in which $\{i,j\} \in E(C_m)$ ($i \ne j$) if and only if $j \equiv i + 1 \pmod m$ or $i \equiv j + 1 \pmod m$. A graph $G$ is \emph{$H$-free} if no induced subgraph $G[W]$ ($W \subseteq V(G)$) is isomorphic to $H$, and \emph{$\mathcal{F}$-free} for a family of graphs $\mathcal{F}$ if $G$ is $H$-free for every $H \in \mathcal{F}$.

A subset $C \subseteq V(G)$ is a \emph{clique} of $G$ if $\{u,v\} \in E(G)$ for all distinct $u,v \in C$ (in particular, $\emptyset$ and all singletons are cliques). A subset $I \subseteq V(G)$ is an \emph{independent set} of $G$ if $\{u,v\} \notin E(G)$ for all $u,v \in I$; we call $I$ a \emph{$k$-indep} of $G$ if $I$ is an independent set of $G$ with $|I| = k$. For an integer $k \ge 0$, a subset $W \subseteq V(G)$ is \emph{$k$-clique-coverable} in $G$ if $W = C_1 \cup \dots \cup C_k$ for some $k$ cliques $C_1,\dots,C_k$ of $G$ (when $k = 0$, the empty union is $\emptyset$, so $W$ is $0$-clique-coverable if and only if $W = \emptyset$). Note that if $W = C_1 \cup \dots \cup C_k$ for cliques $C_i$ of $G$, then $W = (C_1 \cap W) \cup \dots \cup (C_k \cap W)$ for cliques of $G[W]$; thus $W$ is $k$-clique-coverable in $G$ if and only if $W$ is $k$-clique-coverable in $G[W]$.

Following Choe and Jung~\cite[Definitions~1.1, 4.1(1), and~4.6]{CJ25}, let $q \ge 1$ be an integer:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item A graph $H$ belongs to $\mathcal{F}_{q,1}$ if $H \not\cong \ol{K_{q+1}}$ (that is, $\neg(|V(H)| = q + 1 \text{ and } V(H) \text{ is independent in } H)$), $V(H)$ is not $q$-clique-coverable in $H$, and every proper subset $W' \subsetneq V(H)$ is $q$-clique-coverable in $H$. Equivalently, for $W \subseteq V(G)$, $G[W] \in \mathcal{F}_{q,1}$ if and only if $\neg(|W| = q + 1 \text{ and } W \text{ is independent in } G)$, $W$ is not $q$-clique-coverable in $G$, and every $W' \subsetneq W$ is $q$-clique-coverable in $G$.
\item For an integer $j \ge 1$, a graph $H$ on $2j + 2$ vertices is \emph{elementary bipartite} if $V(H)$ admits a partition $V(H) = U \sqcup W$ into disjoint independent sets $U, W$ of $H$ with $|U| = |W| = j + 1$ such that every nonempty proper subset $\emptyset \subsetneq U' \subsetneq U$ satisfies $|N_H(U')| > |U'|$, where $N_H(U') := \{w \in W : \exists u \in U',\, \{u,w\} \in E(H)\}$.
\item $\mathcal{F}_{q,2}$ consists of all graphs isomorphic to $H \sqcup \ol{K_{q-j}}$ for some integer $1 \le j \le q$ and some elementary bipartite graph $H$ on $2j + 2$ vertices. Equivalently, $G[T] \in \mathcal{F}_{q,2}$ if and only if $T = S \sqcup I$ for disjoint subsets $S, I \subseteq V(G)$ and some $1 \le j \le q$ such that $G[S]$ is elementary bipartite on $2j + 2$ vertices, $|I| = q - j$, $I$ is independent in $G$, and $\{s,x\} \notin E(G)$ for all $s \in S$ and $x \in I$.
\end{enumerate}

\begin{theorem}\label{thm:main}
Let $q \ge 1$ be an integer and let $G$ be a finite simple graph. If $G$ is $\mathcal{F}_{q,1}$-free, $\mathcal{F}_{q,2}$-free, and $C_{2q+3}$-free, then $G$ is $\mathcal{F}_{q+1,1}$-free.
\end{theorem}

Restricting Theorem~\ref{thm:main} to $q \ge 3$ answers Question~7.1 of Choe and Jung~\cite[Section~7]{CJ25} affirmatively (and setting $q = 1$ recovers~\cite[Proposition~4.18(1)]{CJ25}). Combined with Theorem~1.3, Lemma~2.10, and Proposition~4.19 of~\cite{CJ25}, Theorem~\ref{thm:main} implies that for every finite simplicial complex $\Delta$, every $q \ge 1$, and every $p \ge 3$, if the Stanley--Reisner ring $S(\sigma_q\Delta)$ satisfies Green--Lazarsfeld property $N_{q+1,p}$, then $S(\sigma_{q+1}\Delta)$ satisfies property $N_{q+2,p-2}$, without assuming property $N_{j+1,1}$ of $S(\sigma_j\Delta)$ for $2 \le j < q$ in~\cite[Corollary~1.4]{CJ25}.

\section{Clique covers, proper colorings, and heredity}

For $k \ge 1$ and $W \subseteq V(G)$, write $[k] := \{1,\dots,k\}$. A \emph{proper $k$-coloring} of $\ol{G}[W]$ is a map $c : W \to [k]$ such that $c(u) \ne c(v)$ whenever $u,v \in W$ satisfy $u \ne v$ and $\{u,v\} \notin E(G)$.

\begin{lemma}[Basic clique-cover and $\mathcal{F}_{k,1}$ properties]\label{lem:basic}
Let $G$ be a graph and $W \subseteq V(G)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every $k \ge 1$, $W$ is $k$-clique-coverable in $G$ if and only if $\ol{G}[W]$ admits a proper $k$-coloring; in particular, if $W$ is $k$-clique-coverable in $G$, then $W$ admits a partition $W = J_1 \sqcup \dots \sqcup J_k$ into $k$ pairwise disjoint cliques of $G$.
\item For every $k \ge 0$ and every independent set $I \subseteq W$ of $G$, if $W$ is $k$-clique-coverable in $G$, then $|I| \le k$.
\item For every $k \ge 0$, if $|W| \le k$, then $W$ is $k$-clique-coverable in $G$; and for every $k \ge 1$, if $|W| = k + 1$ and $W$ is not independent in $G$, then $W$ is $k$-clique-coverable in $G$.
\item For every $k \ge 1$, if $G[W] \in \mathcal{F}_{k,1}$, then $|W| \ge k + 2$ and $W$ contains no $(k+1)$-indep of $G$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), suppose $W = C_1 \cup \dots \cup C_k$ for cliques $C_1,\dots,C_k$ of $G$, and define $c : W \to [k]$ by letting $c(u)$ be the least $i \in [k]$ with $u \in C_i$. If $u,v \in W$ satisfy $u \ne v$ and $c(u) = c(v) = i$, then $u,v \in C_i$, so $\{u,v\} \in E(G)$; thus $c$ is a proper $k$-coloring of $\ol{G}[W]$. Conversely, if $c : W \to [k]$ is a proper $k$-coloring of $\ol{G}[W]$, set $J_i := c^{-1}(i)$ for $i \in [k]$. Then $J_1,\dots,J_k$ are pairwise disjoint with $W = J_1 \sqcup \dots \sqcup J_k$, and any distinct $u,v \in J_i$ satisfy $c(u) = c(v)$, hence $\{u,v\} \in E(G)$, so each $J_i$ is a clique of $G$.

For~(ii), write $W = C_1 \cup \dots \cup C_k$ for cliques $C_i$ of $G$. For each $i \in [k]$, any $u,v \in I \cap C_i$ cannot satisfy $u \ne v$ (else $\{u,v\} \in E(G)$ since $C_i$ is a clique, contradicting that $I$ is independent), so $|I \cap C_i| \le 1$. Since $I = \bigcup_{i=1}^k (I \cap C_i)$, we obtain $|I| \le \sum_{i=1}^k |I \cap C_i| \le k$.

For~(iii), if $|W| = m \le k$, enumerate $W = \{w_1,\dots,w_m\}$ and set $C_i := \{w_i\}$ for $1 \le i \le m$ and $C_i := \emptyset$ for $m < i \le k$; these $k$ cliques cover $W$. If $k \ge 1$, $|W| = k + 1$, and $W$ is not independent in $G$, choose $u,v \in W$ with $\{u,v\} \in E(G)$ (so $u \ne v$). Then $\{u,v\}$ is a clique of $G$ and $|W \setminus \{u,v\}| = k - 1$; covering $W \setminus \{u,v\}$ by $k - 1$ cliques via the preceding sentence and adjoining $\{u,v\}$ covers $W$ by $k$ cliques.

For~(iv), assume $G[W] \in \mathcal{F}_{k,1}$, so $W$ is not $k$-clique-coverable in $G$, every $W' \subsetneq W$ is $k$-clique-coverable in $G$, and $\neg(|W| = k + 1 \text{ and } W \text{ is independent in } G)$. By~(iii), neither $|W| \le k$ nor $|W| = k + 1$ can hold, so $|W| \ge k + 2$. If $I \subseteq W$ were a $(k+1)$-indep of $G$, then $|I| = k + 1 < k + 2 \le |W|$ would give $I \subsetneq W$, so $I$ would be $k$-clique-coverable in $G$, contradicting $|I| \le k$ from~(ii).
\end{proof}

\subsection*{Reduction to \texorpdfstring{$W = V(G)$}{W = V(G)}}
Suppose for contradiction that Theorem~\ref{thm:main} fails for some integer $q \ge 1$ and some $\mathcal{F}_{q,1}$-, $\mathcal{F}_{q,2}$-, and $C_{2q+3}$-free graph $G_0$. Then there exists $W_0 \subseteq V(G_0)$ with $G_0[W_0] \in \mathcal{F}_{q+1,1}$. Put $G := G_0[W_0]$, $V := V(G) = W_0$, and $n := |V|$. Since $G[S] = (G_0[W_0])[S] = G_0[S]$ for every $S \subseteq V$, every induced subgraph of $G$ is an induced subgraph of $G_0$; hence (a) $G$ is $\mathcal{F}_{q,1}$-free, (b) $G$ is $\mathcal{F}_{q,2}$-free, (c) $G$ is $C_{2q+3}$-free, and (d) $G = G[V] \in \mathcal{F}_{q+1,1}$. Applying Lemma~\ref{lem:basic}(iv) to $G[V] \in \mathcal{F}_{q+1,1}$ (with $k = q + 1 \ge 2$) yields:
\begin{itemize}[leftmargin=1.5em]
\item \textbf{(H0-card)} $n = |V| \ge q + 3$;
\item \textbf{(H0-noK)} $G$ contains no $(q+2)$-indep;
\item \textbf{(H0-crit)} $V$ is not $(q+1)$-clique-coverable in $G$, whereas every proper subset $S \subsetneq V$ is $(q+1)$-clique-coverable in $G$.
\end{itemize}
In Sections~3--5 we show that $\mathcal{F}_{q,1}$-freeness, $\mathcal{F}_{q,2}$-freeness, and $G[V] \in \mathcal{F}_{q+1,1}$ force $G \cong C_{2q+3}$, contradicting~(c).

\section{Galleries and color rigidity}

\begin{lemma}[Complement characterization of $\mathcal{F}_{q,1}$-freeness]\label{lem:fq1}
Let $q \ge 1$ and let $G$ be an $\mathcal{F}_{q,1}$-free graph. If $S \subseteq V(G)$ contains no $(q+1)$-indep of $G$, then $S$ is $q$-clique-coverable in $G$.
\end{lemma}

\begin{proof}
We proceed by strong induction on $|S|$. If $|S| = 0$, then $S = \emptyset$ is covered by $q$ copies of $\emptyset$. Now let $|S| \ge 1$ and assume the claim holds for all subsets of size strictly less than $|S|$. Suppose for contradiction that $S$ is not $q$-clique-coverable in $G$. Every proper subset $W' \subsetneq S$ satisfies $|W'| < |S|$ and contains no $(q+1)$-indep of $G$ (since $W' \subseteq S$), so $W'$ is $q$-clique-coverable in $G$ by the induction hypothesis. Moreover, $S$ cannot satisfy both $|S| = q + 1$ and independence in $G$, as $S \subseteq S$ would then be a $(q+1)$-indep of $G$ in $S$. Hence $G[S] \in \mathcal{F}_{q,1}$, contradicting that $G$ is $\mathcal{F}_{q,1}$-free.
\end{proof}

\begin{lemma}[Gallery existence from $\mathcal{F}_{q,2}$-freeness]\label{lem:gallery}
Let $q \ge 1$ and let $G$ be an $\mathcal{F}_{q,2}$-free graph. For any two $(q+1)$-indeps $A, B \subseteq V(G)$ of $G$, there exists a sequence of $(q+1)$-indeps $D_0, D_1, \dots, D_r$ ($r \ge 0$) of $G$ such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $D_0 = A$ and $D_r = B$;
\item $A \cap B \subseteq D_i \subseteq A \cup B$ for all $0 \le i \le r$;
\item $|D_i \cap D_{i+1}| = q$ for all $0 \le i < r$.
\end{enumerate}
\end{lemma}

\begin{proof}
We proceed by strong induction on $d := (q + 1) - |A \cap B| \in \{0,1,\dots,q+1\}$.
\begin{itemize}[leftmargin=1.5em]
\item \emph{Case $d = 0$.} Here $|A \cap B| = q + 1 = |A| = |B|$, forcing $A = B$; take $r = 0$ and $D_0 = A$.
\item \emph{Case $d = 1$.} Here $|A \cap B| = q$; take $r = 1$, $D_0 = A$, and $D_1 = B$.
\item \emph{Case $2 \le d \le q + 1$.} Assume the lemma holds for all pairs of $(q+1)$-indeps $(A',B')$ with $(q + 1) - |A' \cap B'| < d$. Set $I := A \cap B$ and $j := q - |I|$. Since $0 \le |I| = (q + 1) - d \le q - 1$, we have $1 \le j \le q$ and $|I| = q - j$. Put $U := A \setminus I$, $W := B \setminus I$, $S := U \cup W$, and $T := A \cup B$.

Then $U, W, I$ are pairwise disjoint, $T = S \sqcup I$, $|U| = |A| - |I| = j + 1$, and $|W| = |B| - |I| = j + 1$. Since $U \subseteq A$, $W \subseteq B$, and $I \subseteq A \cap B$, the sets $U$, $W$, and $I$ are independent in $G$. Moreover, for any $s \in S$ and $x \in I$, either $s \in U \subseteq A$ (so $s,x \in A$) or $s \in W \subseteq B$ (so $s,x \in B$), whence $\{s,x\} \notin E(G)$.

Because $G$ is $\mathcal{F}_{q,2}$-free, $G[T] \notin \mathcal{F}_{q,2}$. Since $1 \le j \le q$, $T = S \sqcup I$, $|I| = q - j$, $I$ is independent in $G$, and no edge of $G$ joins $S$ to $I$, it follows that $G[S]$ is not elementary bipartite on $2j + 2$ vertices. Because $S = U \sqcup W$ already partitions $S$ into disjoint independent sets of size $j + 1$, there exists a subset $\emptyset \subsetneq U' \subsetneq U$ ($1 \le |U'| \le j$) whose neighborhood $N := \{w \in W : \exists u \in U',\, \{u,w\} \in E(G)\}$ satisfies $|N| \le |U'|$.

Set $W_{\mathrm{bad}} := W \setminus N$. Then $|W_{\mathrm{bad}}| = (j + 1) - |N| \ge (j + 1) - |U'|$ and $U' \cap W_{\mathrm{bad}} = \emptyset$ (as $U \cap W = \emptyset$), so $|U' \cup W_{\mathrm{bad}}| = |U'| + |W_{\mathrm{bad}}| \ge j + 1 > j \ge |U'|$. Choose a subset $K_0$ with $U' \subseteq K_0 \subseteq U' \cup W_{\mathrm{bad}} \subseteq S$ and $|K_0| = j + 1$ (obtained by adjoining $(j + 1) - |U'|$ elements of $W_{\mathrm{bad}}$ to $U'$). We verify three properties of $K_0$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \emph{$K_0$ is independent in $G$:} for any $a,b \in K_0$, if $a,b \in U' \subseteq U$ or $a,b \in W_{\mathrm{bad}} \subseteq W$, then $\{a,b\} \notin E(G)$ since $U$ and $W$ are independent; if $\{a,b\}$ consists of $u \in U'$ and $w \in W_{\mathrm{bad}}$, then $w \notin N$, so $\{u,w\} \notin E(G)$.
\item \emph{$K_0 \cap U \ne \emptyset$ and $K_0 \cap W \ne \emptyset$:} since $\emptyset \ne U' \subseteq K_0 \cap U$, there is $u_0 \in K_0 \cap U$; and if $K_0 \cap W = \emptyset$, then $K_0 \subseteq U' \cup W_{\mathrm{bad}}$ and $W_{\mathrm{bad}} \subseteq W$ would give $K_0 \subseteq U'$, contradicting $|K_0| = j + 1 > |U'|$, so there is $w_0 \in K_0 \cap W$.
\item \emph{$C := K_0 \cup I$ is a $(q+1)$-indep with larger intersections:} since $K_0 \subseteq S$ and $S \cap I = \emptyset$, we have $|C| = |K_0| + |I| = (j + 1) + (q - j) = q + 1$. For any $a,b \in C$, either both lie in $K_0$, both lie in $I$, or one lies in $K_0 \subseteq S$ and the other in $I$; in each case $\{a,b\} \notin E(G)$, so $C$ is a $(q+1)$-indep of $G$ satisfying $I \subseteq C \subseteq S \cup I = A \cup B$. Furthermore, $u_0 \in K_0 \cap U$ satisfies $u_0 \in (A \cap C) \setminus I$ (since $U = A \setminus I$), so $I \sqcup \{u_0\} \subseteq A \cap C$ and $|A \cap C| \ge |I| + 1$; and $w_0 \in K_0 \cap W$ satisfies $w_0 \in (C \cap B) \setminus I$ (since $W = B \setminus I$), so $I \sqcup \{w_0\} \subseteq C \cap B$ and $|C \cap B| \ge |I| + 1$.
\end{enumerate}

Consequently, $(q + 1) - |A \cap C| \le (q + 1) - (|I| + 1) = d - 1 < d$ and $(q + 1) - |C \cap B| \le d - 1 < d$. By the induction hypothesis applied to $(A,C)$, there exist $(q+1)$-indeps $P_0,\dots,P_a$ ($a \ge 0$) with $P_0 = A$, $P_a = C$, $A \cap B \subseteq A \cap C \subseteq P_i \subseteq A \cup C \subseteq A \cup B$ for all $0 \le i \le a$, and $|P_i \cap P_{i+1}| = q$ for all $0 \le i < a$. By the induction hypothesis applied to $(C,B)$, there exist $(q+1)$-indeps $Q_0,\dots,Q_b$ ($b \ge 0$) with $Q_0 = C$, $Q_b = B$, $A \cap B \subseteq C \cap B \subseteq Q_t \subseteq C \cup B \subseteq A \cup B$ for all $0 \le t \le b$, and $|Q_t \cap Q_{t+1}| = q$ for all $0 \le t < b$. If $b = 0$, then $C = B$ and $P_0,\dots,P_a$ is the desired sequence; if $b \ge 1$, then $P_a = C = Q_0$ gives $|P_a \cap Q_1| = |Q_0 \cap Q_1| = q$, so the concatenated sequence $P_0,\dots,P_a,Q_1,\dots,Q_b$ satisfies~(i)--(iii).\qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Gallery step forcing, uniqueness, and normalization]\label{lem:rigidity}
Let $q \ge 1$, let $G$ be a graph, and let $S \subseteq V(G)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $D \subseteq S$ is a $(q+1)$-indep of $G$ and $c : S \to [q+1]$ is a proper $(q+1)$-coloring of $\ol{G}[S]$, then $c|_D : D \to [q+1]$ is a bijection.
\item Let $D, D' \subseteq S$ be $(q+1)$-indeps of $G$ with $|D \cap D'| = q$, and write $Q := D \cap D'$, $D = Q \sqcup \{u\}$, and $D' = Q \sqcup \{w\}$. For every proper $(q+1)$-coloring $c$ of $\ol{G}[S]$, we have $c(u) = c(w)$. In particular, if $c, c'$ are proper $(q+1)$-colorings of $\ol{G}[S]$ with $c|_D = c'|_D$, then $c|_{D'} = c'|_{D'}$.
\item Let $D_0, D_1, \dots, D_r \subseteq S$ ($r \ge 0$) be $(q+1)$-indeps of $G$ with $|D_i \cap D_{i+1}| = q$ for all $0 \le i < r$. If $c, c'$ are proper $(q+1)$-colorings of $\ol{G}[S]$ with $c|_{D_0} = c'|_{D_0}$, then $c|_{D_r} = c'|_{D_r}$.
\item If $\ol{G}[S]$ admits a proper $(q+1)$-coloring $\phi : S \to [q+1]$, $D_0 \subseteq S$ is a $(q+1)$-indep of $G$, and $\beta : D_0 \to [q+1]$ is a bijection, then $\ol{G}[S]$ admits a proper $(q+1)$-coloring $\tilde{\phi} : S \to [q+1]$ with $\tilde{\phi}|_{D_0} = \beta$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), any distinct $x,y \in D$ satisfy $\{x,y\} \notin E(G)$ since $D$ is independent in $G$, so $c(x) \ne c(y)$. Thus $c|_D : D \to [q+1]$ is an injective map between finite sets of equal cardinality $q + 1$, hence a bijection.

For~(ii), by~(i) both $c|_D$ and $c|_{D'}$ are bijections onto $[q+1]$, so $[q+1] = c(Q) \sqcup \{c(u)\} = c(Q) \sqcup \{c(w)\}$, where $|c(Q)| = |Q| = q$. Therefore $\{c(u)\} = [q+1] \setminus c(Q) = \{c(w)\}$, giving $c(u) = c(w)$. If $c|_D = c'|_D$, then for all $z \in Q$ we have $c(z) = c'(z)$, while $c(w) = c(u) = c'(u) = c'(w)$, so $c|_{D'} = c'|_{D'}$.

For~(iii), we prove $c|_{D_i} = c'|_{D_i}$ for all $0 \le i \le r$ by induction on $i$. The base case $i = 0$ holds by hypothesis. If $0 \le i < r$ and $c|_{D_i} = c'|_{D_i}$, applying~(ii) to $D_i, D_{i+1} \subseteq S$ yields $c|_{D_{i+1}} = c'|_{D_{i+1}}$. Setting $i = r$ gives $c|_{D_r} = c'|_{D_r}$.

For~(iv), by~(i) the restriction $\phi|_{D_0} : D_0 \to [q+1]$ is a bijection. Let $\sigma := \beta \circ (\phi|_{D_0})^{-1} : [q+1] \to [q+1]$ and define $\tilde{\phi} := \sigma \circ \phi : S \to [q+1]$. Since $\sigma$ is a bijection, for all $u,v \in S$ with $u \ne v$ and $\{u,v\} \notin E(G)$ we have $\phi(u) \ne \phi(v)$ and hence $\tilde{\phi}(u) \ne \tilde{\phi}(v)$, so $\tilde{\phi}$ is a proper $(q+1)$-coloring of $\ol{G}[S]$. For every $x \in D_0$, $\tilde{\phi}(x) = \beta((\phi|_{D_0})^{-1}(\phi(x))) = \beta(x)$.
\end{proof}

\section{Vertex lower bound and connectedness}

In this section, let $q \ge 1$ and let $G$ be an $\mathcal{F}_{q,1}$-free graph on $V = V(G)$ ($n = |V|$) such that $G = G[V] \in \mathcal{F}_{q+1,1}$, so \textbf{(H0-card)}, \textbf{(H0-noK)}, and \textbf{(H0-crit)} from Section~2 hold.

\begin{lemma}[Structural properties of $G \in \mathcal{F}_{q+1,1}$]\label{lem:crit}
Under the assumptions above:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item Every vertex $v \in V$ has at least one neighbor in $G$.
\item For every clique $C \subseteq V$ of $G$, there exists a $(q+1)$-indep $K \subseteq V \setminus C$ of $G$.
\item For all distinct $x,v \in V$, there exists a $(q+1)$-indep $K \subseteq V$ of $G$ with $x \in K$ and $v \notin K$; in particular, every $x \in V$ lies in at least one $(q+1)$-indep of $G$.
\item $n \ge 2q + 3$.
\item $G$ is connected: there is no partition $V = V_1 \sqcup V_2$ with $V_1 \ne \emptyset$, $V_2 \ne \emptyset$, and $\{a,b\} \notin E(G)$ for all $a \in V_1$ and $b \in V_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~(a).} Suppose $v \in V$ satisfies $\{v,u\} \notin E(G)$ for all $u \in V$, and put $S := V \setminus \{v\}$. If $S$ contained a $(q+1)$-indep $K$ of $G$, then $v \notin K$ and $\{v,u\} \notin E(G)$ for all $u \in K$ would make $K \cup \{v\}$ a $(q+2)$-indep of $G$, contradicting \textbf{(H0-noK)}. Thus $S$ contains no $(q+1)$-indep of $G$, so $S$ is $q$-clique-coverable in $G$ by Lemma~\ref{lem:fq1}. Adjoining the singleton clique $\{v\}$ covers $V = S \cup \{v\}$ by $q + 1$ cliques of $G$, contradicting \textbf{(H0-crit)}.

\emph{Part~(b).} Let $C \subseteq V$ be a clique of $G$. If $V \setminus C$ contained no $(q+1)$-indep of $G$, then $V \setminus C$ would be $q$-clique-coverable in $G$ by Lemma~\ref{lem:fq1}, and adjoining the clique $C$ would cover $V = (V \setminus C) \cup C$ by $q + 1$ cliques of $G$, contradicting \textbf{(H0-crit)}.

\emph{Part~(c).} Suppose for contradiction that $x,v \in V$ satisfy $x \ne v$ and every $(q+1)$-indep of $G$ containing $x$ also contains $v$. Since $V \setminus \{x\} \subsetneq V$, \textbf{(H0-crit)} and Lemma~\ref{lem:basic}(i) provide a partition $V \setminus \{x\} = J_1 \sqcup \dots \sqcup J_{q+1}$ into $q + 1$ pairwise disjoint cliques of $G$. Since $v \in V \setminus \{x\}$, choose $r \in [q+1]$ with $v \in J_r$. By~(b) applied to the clique $J_r$, there exists a $(q+1)$-indep $K \subseteq V \setminus J_r$ of $G$. Since $v \in J_r$, we have $v \notin K$, so our supposition gives $x \notin K$. Thus $K \subseteq (V \setminus \{x\}) \setminus J_r = \bigsqcup_{s \in [q+1] \setminus \{r\}} J_s$ is covered by $q$ cliques of $G$, contradicting $|K| = q + 1$ by Lemma~\ref{lem:basic}(ii). For the second assertion, for any $x \in V$, \textbf{(H0-card)} gives $n \ge q + 3 \ge 4$, so there exists $v \in V \setminus \{x\}$, and choosing $K$ with $x \in K$ and $v \notin K$ yields a $(q+1)$-indep containing $x$.

\emph{Part~(d).} Since $n \ge q + 3 \ge 4$, pick $v \in V$. By \textbf{(H0-crit)} and Lemma~\ref{lem:basic}(i), $V \setminus \{v\} \subsetneq V$ admits a partition $V \setminus \{v\} = I_1 \sqcup \dots \sqcup I_{q+1}$ into $q + 1$ pairwise disjoint cliques of $G$. Fix $r \in [q+1]$; we show $|I_r| \ge 2$:
\begin{itemize}[leftmargin=1.5em]
\item If $|I_r| = 0$, replacing $I_r$ by the singleton clique $\{v\}$ covers $V$ by $q + 1$ cliques of $G$, contradicting \textbf{(H0-crit)}.
\item Suppose $|I_r| = 1$, say $I_r = \{x\}$ with $x \in V \setminus \{v\}$. If $\{v,x\} \in E(G)$, then $\{v,x\}$ is a clique of $G$, and replacing $I_r$ by $\{v,x\}$ covers $V$ by $q + 1$ cliques of $G$, contradicting \textbf{(H0-crit)}; hence $\{v,x\} \notin E(G)$. By~(a) applied to $x$, there exists $y \in V$ with $\{x,y\} \in E(G)$ (so $y \ne x$, and $y \ne v$ because $\{v,x\} \notin E(G)$). By~(c) applied to $y \ne v$, there exists a $(q+1)$-indep $K \subseteq V$ of $G$ with $y \in K$ and $v \notin K$. Because $\{x,y\} \in E(G)$, $y \in K$, and $K$ is independent in $G$, we have $x \notin K$. Hence $K \subseteq (V \setminus \{v\}) \setminus \{x\} = \bigsqcup_{s \in [q+1] \setminus \{r\}} I_s$ is covered by $q$ cliques of $G$, contradicting $|K| = q + 1$ by Lemma~\ref{lem:basic}(ii).
\end{itemize}
Therefore $|I_r| \ge 2$ for every $r \in [q+1]$, so $n - 1 = |V \setminus \{v\}| = \sum_{r=1}^{q+1} |I_r| \ge 2(q + 1)$ and $n \ge 2q + 3$.

\emph{Part~(e).} Suppose for contradiction that $V = V_1 \sqcup V_2$ with $V_1 \ne \emptyset$, $V_2 \ne \emptyset$, and $\{a,b\} \notin E(G)$ for all $a \in V_1$ and $b \in V_2$. First observe that for any $S_1 \subseteq V_1$, $S_2 \subseteq V_2$, and $k \ge 0$, if $S_1 \cup S_2 = C_1 \cup \dots \cup C_k$ for cliques $C_1,\dots,C_k$ of $G$, then no $C_t$ can intersect both $V_1$ and $V_2$ (if $a \in C_t \cap V_1$ and $b \in C_t \cap V_2$, then $a \ne b$ since $V_1 \cap V_2 = \emptyset$, so $\{a,b\} \in E(G)$, impossible); hence setting $M_1 := \{t \in [k] : C_t \subseteq S_1\}$ and $M_2 := [k] \setminus M_1$ (if $t \in M_2$, then $C_t \not\subseteq S_1$ and $C_t \subseteq S_1 \cup S_2$ give an element in $C_t \cap S_2 \subseteq C_t \cap V_2$, whence $C_t \cap V_1 = \emptyset$ and $C_t \subseteq S_2$) shows that $S_1 = \bigcup_{t \in M_1} C_t$ is $|M_1|$-clique-coverable, $S_2 = \bigcup_{t \in M_2} C_t$ is $|M_2|$-clique-coverable, and $|M_1| + |M_2| = k$.

For each $i \in \{1,2\}$, since $\emptyset \ne V_i \subsetneq V$ is $(q+1)$-clique-coverable by \textbf{(H0-crit)}, let $k_i \ge 1$ be the smallest integer such that $V_i$ is $k_i$-clique-coverable in $G$. Adjoining a $k_1$-clique cover of $V_1$ and a $k_2$-clique cover of $V_2$ covers $V$ by $k_1 + k_2$ cliques, so \textbf{(H0-crit)} forces $k_1 + k_2 \ge q + 2$.

Now fix $i \in \{1,2\}$, let $j$ be the unique element of $\{1,2\} \setminus \{i\}$, and take any $u \in V_i$. Since $V \setminus \{u\} = (V_i \setminus \{u\}) \sqcup V_j \subsetneq V$ is $(q+1)$-clique-coverable by \textbf{(H0-crit)}, the observation above yields integers $r_i, r_j \ge 0$ with $r_i + r_j = q + 1$ such that $V_i \setminus \{u\}$ is $r_i$-clique-coverable and $V_j$ is $r_j$-clique-coverable. Minimality of $k_j$ gives $r_j \ge k_j$. Adjoining $\{u\}$ to an $r_i$-clique cover of $V_i \setminus \{u\}$ covers $V_i$ by $r_i + 1$ cliques, so $k_i \le r_i + 1 = (q + 2) - r_j \le (q + 2) - k_j$. Consequently, $k_1 + k_2 = q + 2$, and $r_i = (q + 1) - r_j \le (q + 1) - k_j = k_i - 1$; adjoining $(k_i - 1) - r_i$ empty cliques shows that $V_i \setminus \{u\}$ is $(k_i - 1)$-clique-coverable for every $u \in V_i$.

In particular, for each $i \in \{1,2\}$, Lemma~\ref{lem:basic}(ii) implies that every independent set $A \subseteq V_i$ of $G$ satisfies $|A| \le k_i$; moreover, if $|A| = k_i$, then $A = V_i$ (for if there existed $u \in V_i \setminus A$, then $A \subseteq V_i \setminus \{u\}$ would be $(k_i - 1)$-clique-coverable, forcing $|A| \le k_i - 1$ by Lemma~\ref{lem:basic}(ii)). Let $\alpha_i := \max\{|A| : A \subseteq V_i \text{ independent in } G\} \le k_i$ for $i \in \{1,2\}$. Because no edge of $G$ joins $V_1$ to $V_2$, the union of an independent set in $V_1$ and an independent set in $V_2$ is independent in $G$, so \textbf{(H0-noK)} gives $\alpha_1 + \alpha_2 \le q + 1 = k_1 + k_2 - 1$.
\begin{itemize}[leftmargin=1.5em]
\item If $\alpha_1 \le k_1 - 1$ and $\alpha_2 \le k_2 - 1$, then every independent set $K \subseteq V$ of $G$ satisfies $|K| = |K \cap V_1| + |K \cap V_2| \le \alpha_1 + \alpha_2 \le k_1 + k_2 - 2 = q$, contradicting~(b) with $C = \emptyset$.
\item Otherwise $\alpha_i = k_i$ for some $i \in \{1,2\}$; let $j$ be the unique element of $\{1,2\} \setminus \{i\}$. Choosing an independent set $A \subseteq V_i$ of size $\alpha_i = k_i$ gives $A = V_i$, so $V_i$ itself is an independent set of size $k_i \ge 1$, while $\alpha_j \le (q + 1) - k_i = k_j - 1$. Pick any $u \in V_i$; then $|V_i \setminus \{u\}| = k_i - 1$, so every independent set $K \subseteq V \setminus \{u\} = (V_i \setminus \{u\}) \sqcup V_j$ satisfies $|K| = |K \cap (V_i \setminus \{u\})| + |K \cap V_j| \le (k_i - 1) + \alpha_j \le (k_i - 1) + (k_j - 1) = q$. By Lemma~\ref{lem:fq1}, $V \setminus \{u\}$ is $q$-clique-coverable in $G$, and adjoining $\{u\}$ covers $V$ by $q + 1$ cliques, contradicting \textbf{(H0-crit)}.\qedhere
\end{itemize}
\end{proof}

\section{Gallery monodromy and proof of \texorpdfstring{Theorem~\ref{thm:main}}{Theorem 1}}

\begin{lemma}[Gallery monodromy]\label{lem:monodromy}
Let $q \ge 1$ and let $G$ be an $\mathcal{F}_{q,1}$- and $\mathcal{F}_{q,2}$-free graph on $V = V(G)$ such that $G = G[V] \in \mathcal{F}_{q+1,1}$. For every $(q+1)$-indep $A \subseteq V$ of $G$, there exist $(q+1)$-indeps $D, D' \subseteq V$ of $G$ such that $|D \cap D'| = q$ and $A \cup D \cup D' = V$.
\end{lemma}

\begin{proof}
Suppose for contradiction that $A \cup D \cup D' \subsetneq V$ for every pair of $(q+1)$-indeps $D, D' \subseteq V$ of $G$ with $|D \cap D'| = q$. Fix a bijection $c_A : A \to [q+1]$ (since $|A| = q + 1$).

\emph{Step 1: Local gallery colorings.} Let $B \subseteq V$ be any $(q+1)$-indep of $G$. By Lemma~\ref{lem:crit}(d), $|A \cup B| \le |A| + |B| = 2q + 2 < 2q + 3 \le n$, so $A \cup B \subsetneq V$. By \textbf{(H0-crit)}, Lemma~\ref{lem:basic}(i), and Lemma~\ref{lem:rigidity}(iv) (with $S = A \cup B$, $D_0 = A$, and $\beta = c_A$), $\ol{G}[A \cup B]$ admits a proper $(q+1)$-coloring $\phi_{A,B} : A \cup B \to [q+1]$ satisfying $\phi_{A,B}|_A = c_A$. Define $c_{A,B} := \phi_{A,B}|_B : B \to [q+1]$. By Lemma~\ref{lem:rigidity}(i), $c_{A,B}$ is a bijection onto $[q+1]$. Moreover, for any proper $(q+1)$-coloring $\phi'$ of $\ol{G}[A \cup B]$ satisfying $\phi'|_A = c_A$, Lemma~\ref{lem:gallery} supplies a gallery $A = P_0,\dots,P_a = B$ of $(q+1)$-indeps in $A \cup B$ with $|P_i \cap P_{i+1}| = q$, so Lemma~\ref{lem:rigidity}(iii) yields $\phi'|_B = \phi_{A,B}|_B = c_{A,B}$.

\emph{Step 2: Adjacent-step compatibility.} Let $D, D' \subseteq V$ be $(q+1)$-indeps of $G$ with $|D \cap D'| = q$, writing $Q := D \cap D'$, $D = Q \sqcup \{u\}$, and $D' = Q \sqcup \{w\}$. By our supposition, $S := A \cup D \cup D' \subsetneq V$, so \textbf{(H0-crit)}, Lemma~\ref{lem:basic}(i), and Lemma~\ref{lem:rigidity}(iv) give a proper $(q+1)$-coloring $\Phi : S \to [q+1]$ of $\ol{G}[S]$ with $\Phi|_A = c_A$. Since $\Phi|_{A \cup D}$ and $\Phi|_{A \cup D'}$ are proper $(q+1)$-colorings extending $c_A$, uniqueness in Step~1 gives $\Phi|_D = c_{A,D}$ and $\Phi|_{D'} = c_{A,D'}$. Hence:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item for every $z \in Q = D \cap D'$, $c_{A,D}(z) = \Phi(z) = c_{A,D'}(z)$;
\item by Lemma~\ref{lem:rigidity}(ii) applied to $\Phi$ on $D, D' \subseteq S$, $c_{A,D}(u) = \Phi(u) = \Phi(w) = c_{A,D'}(w)$.
\end{enumerate}

\emph{Step 3: Well-defined global map.} By Lemma~\ref{lem:crit}(c), every vertex $x \in V$ belongs to at least one $(q+1)$-indep of $G$. Suppose $B, B' \subseteq V$ are $(q+1)$-indeps of $G$ with $x \in B \cap B'$. By Lemma~\ref{lem:gallery}, there exist $(q+1)$-indeps $B = D_0, D_1, \dots, D_r = B'$ of $G$ with $B \cap B' \subseteq D_i$ for all $0 \le i \le r$ and $|D_i \cap D_{i+1}| = q$ for all $0 \le i < r$. We prove $c_{A,D_i}(x) = c_{A,B}(x)$ for all $0 \le i \le r$ by induction on $i$: for $i = 0$ we have $D_0 = B$; and if $0 \le i < r$ and $c_{A,D_i}(x) = c_{A,B}(x)$, then $x \in B \cap B' \subseteq D_i \cap D_{i+1}$, so Step~2(i) gives $c_{A,D_{i+1}}(x) = c_{A,D_i}(x) = c_{A,B}(x)$. At $i = r$ we get $c_{A,B'}(x) = c_{A,B}(x)$. Thus setting $c_0(x) := c_{A,B}(x)$ for any $(q+1)$-indep $B \ni x$ defines a map $c_0 : V \to [q+1]$ satisfying $c_0|_B = c_{A,B}$ for every $(q+1)$-indep $B$ of $G$.

\emph{Step 4: Properness of $c_0$ on $\ol{G}$.} Let $x, y \in V$ satisfy $x \ne y$ and $\{x,y\} \notin E(G)$. By Lemma~\ref{lem:crit}(c), choose $(q+1)$-indeps $B_1 \ni x$ and $B_2 \ni y$ of $G$. Since $|B_1 \cup B_2| \le 2q + 2 < 2q + 3 \le n$, we have $B_1 \cup B_2 \subsetneq V$. Because $c_{A,B_1} : B_1 \to [q+1]$ is a bijection, \textbf{(H0-crit)}, Lemma~\ref{lem:basic}(i), and Lemma~\ref{lem:rigidity}(iv) yield a proper $(q+1)$-coloring $\psi : B_1 \cup B_2 \to [q+1]$ of $\ol{G}[B_1 \cup B_2]$ with $\psi|_{B_1} = c_{A,B_1}$. By Lemma~\ref{lem:gallery}, choose $(q+1)$-indeps $B_1 = E_0, E_1, \dots, E_s = B_2$ of $G$ in $B_1 \cup B_2$ with $|E_t \cap E_{t+1}| = q$ for all $0 \le t < s$. We prove $\psi|_{E_t} = c_{A,E_t}$ for all $0 \le t \le s$ by induction on $t$:
\begin{itemize}[leftmargin=1.5em]
\item For $t = 0$, $\psi|_{E_0} = \psi|_{B_1} = c_{A,B_1}$.
\item Suppose $0 \le t < s$ and $\psi|_{E_t} = c_{A,E_t}$. Write $Q_t := E_t \cap E_{t+1}$, $E_t = Q_t \sqcup \{u_t\}$, and $E_{t+1} = Q_t \sqcup \{w_t\}$. For every $z \in Q_t$, Step~2(i) gives $\psi(z) = c_{A,E_t}(z) = c_{A,E_{t+1}}(z)$; and Lemma~\ref{lem:rigidity}(ii) applied to $\psi$ on $E_t, E_{t+1} \subseteq B_1 \cup B_2$ together with Step~2(ii) gives $\psi(w_t) = \psi(u_t) = c_{A,E_t}(u_t) = c_{A,E_{t+1}}(w_t)$. Hence $\psi|_{E_{t+1}} = c_{A,E_{t+1}}$.
\end{itemize}
At $t = s$, $\psi|_{B_2} = c_{A,B_2}$. Since $\psi$ is proper on $\ol{G}[B_1 \cup B_2]$ and $x \in B_1, y \in B_2$ satisfy $x \ne y$ and $\{x,y\} \notin E(G)$, we get $c_0(x) = c_{A,B_1}(x) = \psi(x) \ne \psi(y) = c_{A,B_2}(y) = c_0(y)$. Thus $c_0$ is a proper $(q+1)$-coloring of $\ol{G}[V]$, so $V$ is $(q+1)$-clique-coverable in $G$ by Lemma~\ref{lem:basic}(i), contradicting \textbf{(H0-crit)}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
With $G = G[V] \in \mathcal{F}_{q+1,1}$ ($n = |V|$) from the reduction in Section~2, we derive $G \cong C_{2q+3}$ in three steps.

\emph{Step 1: $n = 2q + 3$ and the unique-edge complement invariant.} By Lemma~\ref{lem:crit}(b) applied to $C = \emptyset$, $G$ has a $(q+1)$-indep $A_0 \subseteq V$. By Lemma~\ref{lem:monodromy}, there exist $(q+1)$-indeps $D_0, D_0' \subseteq V$ of $G$ with $|D_0 \cap D_0'| = q$ and $A_0 \cup D_0 \cup D_0' = V$. Since $|D_0 \cup D_0'| = |D_0| + |D_0'| - |D_0 \cap D_0'| = q + 2$, we have $n = |A_0 \cup (D_0 \cup D_0')| \le |A_0| + |D_0 \cup D_0'| = (q + 1) + (q + 2) = 2q + 3$. Combined with Lemma~\ref{lem:crit}(d) ($n \ge 2q + 3$), we get $n = 2q + 3$.

Now let $A \subseteq V$ be an arbitrary $(q+1)$-indep of $G$. Lemma~\ref{lem:monodromy} yields $(q+1)$-indeps $D, D' \subseteq V$ of $G$ with $|D \cap D'| = q$ (so $|D \cup D'| = q + 2$) and $A \cup (D \cup D') = V$. Since $|A| + |D \cup D'| = (q + 1) + (q + 2) = 2q + 3 = |V| = |A \cup (D \cup D')|$, we have $A \cap (D \cup D') = \emptyset$ and $D \cup D' = V \setminus A$. Write $Q := D \cap D'$ ($|Q| = q$), $D = Q \sqcup \{a\}$, and $D' = Q \sqcup \{b\}$ ($a \ne b$, $a,b \notin Q$), so $V \setminus A = Q \sqcup \{a,b\}$. For any two distinct vertices $x, y \in V \setminus A$ with $\{x,y\} \ne \{a,b\}$, either $a \notin \{x,y\}$ (so $x,y \in Q \sqcup \{b\} = D'$) or $b \notin \{x,y\}$ (so $x,y \in Q \sqcup \{a\} = D$); since $D$ and $D'$ are independent in $G$, $\{x,y\} \notin E(G)$. If $\{a,b\} \notin E(G)$ held as well, then $V \setminus A$ would be a $(q+2)$-indep of $G$, contradicting \textbf{(H0-noK)}. Therefore $\{a,b\}$ is the unique edge of $G[V \setminus A]$, and both $(V \setminus A) \setminus \{b\} = D$ and $(V \setminus A) \setminus \{a\} = D'$ are $(q+1)$-indeps of $G$.

\emph{Step 2: Every vertex of $G$ has degree $2$.} Let $v \in V$. By Lemma~\ref{lem:crit}(a), choose $u \in V$ with $\{u,v\} \in E(G)$ (so $u \ne v$ and $\{u,v\}$ is a clique of $G$). By Lemma~\ref{lem:crit}(b) applied to $C = \{u,v\}$, choose a $(q+1)$-indep $A \subseteq V \setminus \{u,v\}$ of $G$. Then $u,v \in V \setminus A$ and $\{u,v\} \in E(G)$, so Step~1 applied to $A$ shows that $\{u,v\}$ is the unique edge of $G[V \setminus A]$ (hence $u$ is the unique neighbor of $v$ in $V \setminus A$) and that $E := (V \setminus A) \setminus \{v\}$ is a $(q+1)$-indep of $G$. Applying Step~1 to $E$, whose complement in $V$ is $V \setminus E = A \sqcup \{v\}$, the subgraph $G[A \sqcup \{v\}]$ has a unique edge $e'$. Because $A$ is independent in $G$, $e'$ cannot have both endpoints in $A$, so $e' = \{v,w\}$ for a unique $w \in A$, and $w$ is the unique neighbor of $v$ in $A$. Since $V = A \sqcup (V \setminus A)$, the exact neighbor set of $v$ in $G$ is $\{u,w\}$ with $u \in V \setminus A$ and $w \in A$ ($u \ne w$), so $\deg_G(v) = 2$.

\emph{Step 3: $G \cong C_{2q+3}$.} Put $m := n = 2q + 3 \ge 5$ (as $q \ge 1$). Call a tuple $(p_0,\dots,p_{L-1})$ of $L \ge 1$ pairwise distinct vertices of $V$ a \emph{simple path} if $\{p_t, p_{t+1}\} \in E(G)$ for all $0 \le t < L - 1$. Since $V \ne \emptyset$ and every simple path has length $L \le m$, choose a simple path $(p_0,\dots,p_{L-1})$ maximizing $L$. Notice $L \ge 3$: starting from any $p_0' \in V$, pick a neighbor $p_1'$ of $p_0'$ and pick the neighbor $p_2' \ne p_0'$ of $p_1'$ using $\deg_G(p_1') = 2$; since $G$ is loopless, $p_0', p_1', p_2'$ are pairwise distinct and form a simple path of length~$3$.

Set $S := \{p_0,\dots,p_{L-1}\}$. Since $\deg_G(p_{L-1}) = 2$ and $\{p_{L-1}, p_{L-2}\} \in E(G)$, let $z \ne p_{L-2}$ be the second neighbor of $p_{L-1}$ in $G$. If $z \notin S$, then $(p_0,\dots,p_{L-1},z)$ would be a simple path of length $L + 1$, contradicting maximality of $L$; hence $z \in S$. Because $z \ne p_{L-1}$ (looplessness) and $z \ne p_{L-2}$, we have $z = p_k$ for some $0 \le k \le L - 3$. If $k \ge 1$, then $0 \le k - 1 < k < k + 1 \le L - 2 < L - 1$, so $p_{k-1}$, $p_{k+1}$, and $p_{L-1}$ are three pairwise distinct neighbors of $p_k$ in $G$, contradicting $\deg_G(p_k) = 2$. Therefore $k = 0$, and $\{p_{L-1}, p_0\} \in E(G)$.

For each $t \in \{0,\dots,L-1\}$, set $t^- := (t - 1) \bmod L$ and $t^+ := (t + 1) \bmod L$. Since $L \ge 3$, we have $t^- \ne t^+$, so $p_{t^-}$ and $p_{t^+}$ are two distinct vertices in $S$; moreover, $\{p_t, p_{t^-}\} \in E(G)$ and $\{p_t, p_{t^+}\} \in E(G)$ (for $1 \le t \le L - 2$, $\{t^-, t^+\} = \{t - 1, t + 1\}$; for $t = 0$, $\{0^-, 0^+\} = \{L - 1, 1\}$; for $t = L - 1$, $\{(L-1)^-, (L-1)^+\} = \{L - 2, 0\}$). Since $\deg_G(p_t) = 2$, the exact neighbor set of $p_t$ in $V$ is $\{p_{t^-}, p_{t^+}\} \subseteq S$.

Consequently, no edge of $G$ joins $S$ to $V \setminus S$. Since $S \ne \emptyset$, Lemma~\ref{lem:crit}(e) forces $V \setminus S = \emptyset$, so $S = V$ and $L = |S| = m = 2q + 3$. Finally, for all $0 \le i,j < m$ with $i \ne j$, $\{p_i, p_j\} \in E(G)$ holds if and only if $j \in \{i^-, i^+\}$, i.e., $j \equiv i + 1 \pmod m$ or $i \equiv j + 1 \pmod m$. Thus $i \mapsto p_i$ is an isomorphism $C_{2q+3} \xrightarrow{\sim} G$, contradicting that $G$ is $C_{2q+3}$-free and completing the proof.
\end{proof}

\nocite{LeanRepo}
\section*{Verification and Acknowledgments}
AI tools alongside formal and computational checks were used in working out and verifying the results in this note. A complete Lean~4 formalization of Theorem~\ref{thm:main} (verified without \texttt{sorry} or non-standard axioms) is available at~\cite{LeanRepo}.

\end{document}